\documentclass[11pt,reqno]{amsart}

\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage[margin=1.15in]{geometry}
\usepackage{hyperref}

\newtheorem{theorem}{Theorem}[section]
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{lemma}[theorem]{Lemma}

\numberwithin{equation}{section}
\title{Goldbach numbers in intervals of length $4.45 \log^2 x$ under the Riemann Hypothesis}
\author{Steve Hubbard}
\email{sthubbar@gmail.com}
\subjclass[2020]{Primary 11P32; Secondary 11M26, 11N05, 11Y35}
\keywords{Goldbach numbers, short intervals, Riemann Hypothesis, explicit bounds}

\begin{document}

\begin{abstract}
Assuming the Riemann Hypothesis, we prove that for every real $x \ge 3$ the interval $(x, x + 4.45 \log^2 x)$ contains an even integer that is a sum of two odd primes. Chirre and Hagen had the constant $123$ in place of $4.45$. We follow their mean square method with two main changes. First, we show that the mean square of $\psi((1+\delta)y) - \psi(y) - \delta y$ over $1 \le y \le x$ is at most $1.0069\,\delta \log^2(2.0001/\delta)\, x^2$ for $x \ge 10^{13}$ and $0 < \delta \le 10^{-13}$, where the earlier constant was $2.2258$. The proof uses a smooth weight that gives a positive kernel over pairs of zeros, and a bound for the diagonal sum by explicit pieces. Second, we weight the bilinear identity for primes in short intervals by a piecewise linear function, chosen so that the weight on the error term is nonincreasing and Abel summation applies. A later preprint of the author gives, also under the Riemann Hypothesis, the length $2.19\log^2 x$ for every real $x \ge 4$, by a refinement of the same method; that result is not proved here.
\end{abstract}

\maketitle

\section{Introduction}

\begin{theorem}\label{thm:main}
Assume the Riemann Hypothesis. For every real $x \ge 3$ the interval $(x, x + 4.45 \log^2 x)$ contains a Goldbach number, that is, an even integer that is a sum of two odd primes.
\end{theorem}

The estimate behind Theorem \ref{thm:main} is the following short interval mean square bound, proved as Proposition \ref{prop:Jpsi}.

\begin{theorem}\label{thm:J}
Assume the Riemann Hypothesis. For all $x \ge 10^{13}$ and $0 < \delta \le 10^{-13}$,
\[
J_\psi(x, \delta) \le 1.0069 \, \delta \log^2\!\left(\frac{2.0001}{\delta}\right) x^2,
\]
with $J_\psi$ as in \eqref{eq:Jpsi-def}. The constant in \cite[Theorem 2]{ChirreHagen2025} is $2.2258$.
\end{theorem}

Assuming the Riemann Hypothesis, K\'atai \cite{Katai1967} and Montgomery and Vaughan \cite{MV1975} proved that for some constant $C > 0$ every interval $(x, x + C \log^2 x)$ with $x$ sufficiently large contains a Goldbach number, by an argument that relates Goldbach numbers to primes in short intervals and to Selberg's mean square bound, as Goldston \cite[p.~285]{Goldston1990} explains. Cully-Hugill and Dudek \cite[Theorem 1.3]{CHD2024} made this result explicit with $C = 9696$ for all $x \ge 2$, and Chirre and Hagen \cite[Theorem 1]{ChirreHagen2025} reduced the constant to $C = 123$. The binary Goldbach conjecture itself remains open; the result here concerns Goldbach numbers in short intervals under the Riemann Hypothesis.

The constant $4.45$ was first posted in October 2026 and is no longer the smallest. In November 2026 Vynohradov \cite{Vynohradov} announced, also under the Riemann Hypothesis and by a different argument, first the length $2\log^2 x$ for $x \ge 4$ and then, a few days later, the length $\log^2 x$ for $x \ge 4.0462\dots$; see \cite[Section 1]{Hubbard219} for that work and what it rests on. The author's preprint \cite{Hubbard219}, posted in December 2026, has a larger constant than these; it gives a proof, also under the Riemann Hypothesis, that $(x, x + 2.19\log^2 x]$ contains a Goldbach number for every real $x \ge 4$. It keeps the diagonal bound of Lemma \ref{lem:diag} below and changes the weight in the mean square and the pairing in Section \ref{sec:bilinear}. The present paper gives the full proof of Lemma \ref{lem:diag} and of the unweighted bound of Theorem \ref{thm:J}, whose constant is new as far as we know, though our search was not exhaustive.

Our proof follows the mean square framework of Chirre and Hagen \cite{ChirreHagen2025} and departs from it in five places.
\begin{enumerate}
\item To bound the mean square over $[1, x]$, we replace the averaging technique of Saffari and Vaughan and the splitting into geometric ranges, both used in \cite[Section 3]{ChirreHagen2025}, by the smooth weight $W(u) = \min(1, u^{-4})$. Every off-diagonal term then carries the positive kernel $4/(4 + (\gamma_i - \gamma_j)^2)$, and the inner sum over zero ordinates is bounded directly by $\log|\gamma_i|$ (Lemmas \ref{lem:HadamardK} and \ref{lem:smooth-mean-square}).
\item We bound the diagonal sum through the exact modulus of the short interval coefficient, Taylor majorants for $1 - \cos$, and a partition of the range of $\delta|\gamma|$ into short pieces (Lemma \ref{lem:diag}). With the first change this lowers the mean square constant from $2.2258$ to $1.0069$.
\item The term by term integration of \cite[Section 3]{ChirreHagen2025} is replaced by Fatou's lemma.
\item The passage from $\psi$ to $\theta$ in Lemma \ref{lem:transfer} is an elementary bound, valid for $X \ge 5 \cdot 10^{17}$ and $0 < \delta \le 10^{-13}$ with $\delta\sqrt{X} < 1$, in place of the Plancherel argument of \cite[Section 4]{ChirreHagen2025}.
\item Instead of deducing the theorem from the mean square on an interval $[ax, x]$ with $\delta = h/(2x)$ as in \cite[Section 5]{ChirreHagen2025}, we take $\delta = h/x$ and integrate $A(t)A(x - t) = 0$, with $A$ as in \eqref{eq:AE-def}, against a piecewise linear weight $\varphi$. This gives a nonincreasing weight on the quadratic error term and allows Abel summation over $256$ equal steps.
\end{enumerate}
The paper is written for analytic number theorists working on explicit estimates in short intervals.

\section{Notation and inputs}

Throughout the paper, $\Lambda(n)$ denotes the von Mangoldt function, $\psi(x) = \sum_{n \le x} \Lambda(n)$, and $\theta(x) = \sum_{p \le x} \log p$, where $p$ runs over primes. Under the Riemann Hypothesis, the nontrivial zeros of the Riemann zeta function $\zeta(s)$ take the form $\rho = 1/2 + i\gamma$ with $\gamma \in \mathbb{R}$. We write $N(T)$ for the number of nontrivial zeros $\rho = \beta + i\gamma$ with $0 < \gamma \le T$, counted with multiplicity. Sums over $\gamma$ run over the ordinates of both signs, with multiplicity. For $\delta > 0$ and $\rho = 1/2 + i\gamma$, we define the short interval coefficient
\begin{equation}\label{eq:cdelta-def}
c_\delta(\rho) = c_\delta(\gamma) = \frac{(1+\delta)^{1/2 + i\gamma} - 1}{1/2 + i\gamma}.
\end{equation}
For $x \ge 2$ and $\delta > 0$, we define the short interval mean squares
\begin{equation}\label{eq:Jpsi-def}
J_\psi(x, \delta) = \int_1^x \bigl(\psi((1+\delta)y) - \psi(y) - \delta y\bigr)^2 \, dy, \qquad J_\theta(x, \delta) = \int_1^x \bigl(\theta((1+\delta)y) - \theta(y) - \delta y\bigr)^2 \, dy.
\end{equation}

Table \ref{tab:notation} collects the notation used in more than one place.

\begin{table}[ht]
\centering
\caption{Notation.}\label{tab:notation}
\small
\begin{tabular}{@{}ll@{}}
\toprule
Symbol & Meaning \\
\midrule
$c_\delta(\gamma)$ & Short interval coefficient, \eqref{eq:cdelta-def} \\
$J_\psi$, $J_\theta$ & Short interval mean squares, \eqref{eq:Jpsi-def} \\
$W$ & Smooth weight $\min(1, u^{-4})$, Lemma \ref{lem:smooth-mean-square} \\
$\ell$ & $\log(1/\delta)$ \\
$S_2$, $S_1$, $S_0$, $S_*$ & $\delta\ell^2$, $\delta\ell$, $\delta$, $\delta^2(\ell + 5)^2$, Lemma \ref{lem:diag} \\
$v$ & Scaled variable $\delta|\gamma|$, Lemma \ref{lem:diag} \\
$V$, $B$ & Short interval error and secondary term, Proposition \ref{prop:Jpsi} \\
$A$, $E$ & Short interval prime sum and its error, \eqref{eq:AE-def} \\
$\varphi$, $w$ & Weights of the bilinear argument, \eqref{eq:phi-weight}, \eqref{eq:w-def} \\
$R$ & $\theta(u) - u$ \\
$M$, $K$, $U$ & Main term, cross term and Abel constants, \eqref{eq:M-def}, \eqref{eq:K-def}, \eqref{eq:U-def} \\
\bottomrule
\end{tabular}
\end{table}

We state the inputs with their published sources, and we prove the second one, Lemma \ref{lem:HadamardK}.

\begin{lemma}[{\cite[Equation (12.1), p.~397, and Theorem 12.5, p.~400]{MV2007}}]\label{lem:ExplicitA}
Assume the Riemann Hypothesis. For every $\delta > 0$ and almost every $y \ge 2$,
\begin{equation}\label{eq:ExplicitA}
\psi((1+\delta)y) - \psi(y) - \delta y = -\lim_{T \to \infty} \sum_{|\gamma| \le T} c_\delta(\rho) y^{1/2 + i\gamma} + \frac{1}{2}\log\frac{1 - y^{-2}}{1 - ((1+\delta)y)^{-2}}.
\end{equation}
\end{lemma}

Equation \eqref{eq:ExplicitA} is the difference of von Mangoldt's explicit formula \cite[Equation (12.1)]{MV2007} at $(1+\delta)y$ and at $y$, when neither endpoint is a prime power; the formula is proved in \cite{MV2007} as Theorem 12.5. Here and below $y^s = \exp(s \log y)$ with the real logarithm, for $y > 0$ and complex $s$.

\begin{lemma}\label{lem:HadamardK}
Assume the Riemann Hypothesis. For every nontrivial zero ordinate $\gamma$ of $\zeta(s)$ and every finite family of nontrivial zero ordinates $\gamma'$ counted with multiplicity,
\begin{equation}\label{eq:HadamardK}
\sum_{\gamma'} \frac{4}{4 + (\gamma - \gamma')^2} \le \log|\gamma|.
\end{equation}
\end{lemma}

\begin{proof}
Since each summand is positive, it is enough to bound the sum over all nontrivial zero ordinates $\gamma'$ counted with multiplicity. Write $\rho' = 1/2 + i\gamma'$. Setting $s = 5/2 + i\gamma$, we have
\begin{equation}\label{eq:Hadamard-sum-id}
\sum_{\gamma'} \frac{4}{4 + (\gamma - \gamma')^2} = 2 \sum_{\gamma'} \operatorname{Re}\frac{1}{s - \rho'}.
\end{equation}
By the partial fraction decomposition of $\xi'(s)/\xi(s)$ \cite[Corollary 10.14, p.~349]{MV2007},
\[
\frac{\xi'(s)}{\xi(s)} = b_0 + \sum_{\rho} \left(\frac{1}{s - \rho} + \frac{1}{\rho}\right), \qquad b_0 = -\sum_{\rho} \operatorname{Re}\frac{1}{\rho},
\]
and the identity $\xi(s) = (s - 1)\pi^{-s/2}\Gamma(s/2 + 1)\zeta(s)$, taking real parts and doubling gives
\begin{equation}\label{eq:Hadamard-partial}
2\sum_{\gamma'} \operatorname{Re}\frac{1}{s - \rho'} = \operatorname{Re}\frac{\Gamma'}{\Gamma}\!\left(\frac{s}{2} + 1\right) - \log\pi + 2\operatorname{Re}\frac{\zeta'}{\zeta}(s) + 2\operatorname{Re}\frac{1}{s - 1}.
\end{equation}
We first show that
\begin{equation}\label{eq:digamma-log}
\operatorname{Re}\frac{\Gamma'}{\Gamma}(z) \le \log|z| \qquad \text{for } \operatorname{Re} z \ge \tfrac{1}{2}.
\end{equation}
By \cite[Equation (C.10), p.~522]{MV2007}, $\frac{\Gamma'}{\Gamma}(z)$ is the limit of $\log N - \sum_{n=0}^{N} \frac{1}{z + n}$ as $N \to \infty$. Applying the Euler and Maclaurin formula to the sum, and then integrating by parts once more, we get
\[
\frac{\Gamma'}{\Gamma}(z) = \log z - \frac{1}{2z} + \int_0^\infty \frac{\{u\} - 1/2}{(u + z)^2}\,du = \log z - \frac{1}{2z} - \int_0^\infty \frac{\{u\}(1 - \{u\})}{(u + z)^3}\,du .
\]
Since $0 \le \{u\}(1 - \{u\}) \le \frac14$ and $|u + z|^2 \ge u^2 + |z|^2$, the last integral has modulus at most $\frac14\int_0^\infty (u^2 + |z|^2)^{-3/2}\,du = \frac{1}{4|z|^2}$. This is at most $\frac{\operatorname{Re} z}{2|z|^2} = \operatorname{Re}\frac{1}{2z}$ when $\operatorname{Re} z \ge \frac12$, which proves \eqref{eq:digamma-log}. Applying it at $z = \frac{9}{4} + \frac{i\gamma}{2}$ yields
\begin{equation}\label{eq:digamma-bound}
\operatorname{Re}\frac{\Gamma'}{\Gamma}\!\left(\frac{9}{4} + \frac{i\gamma}{2}\right) \le \log\left|\frac{9}{4} + \frac{i\gamma}{2}\right| \le \log|\gamma| - \log 2 + \frac{81}{8\gamma^2}.
\end{equation}
On the line $\operatorname{Re}(s) = 5/2$, the Dirichlet series for $\zeta'/\zeta$ yields $\operatorname{Re}\frac{\zeta'}{\zeta}(s) \le -\frac{\zeta'}{\zeta}(5/2) = 0.28874\dots < 0.2888$, while $2\operatorname{Re}\frac{1}{s-1} = \frac{3}{9/4 + \gamma^2} < \frac{3}{\gamma^2}$. The value comes from $-\frac{\zeta'}{\zeta}(5/2) = \sum_n \Lambda(n)n^{-5/2}$: the terms with $n \le 10^6$ sum to $0.28874068\dots$, and since $\Lambda(n) \le \log n$ the rest is at most $\int_{10^6}^\infty t^{-5/2}\log t\,dt < 10^{-8}$. Since $|\gamma| \ge 14$ by Lemma \ref{lem:Ordinates14}, and
\begin{equation}\label{eq:Hadamard-margin}
-\log(2\pi) + 2(0.2888) + \frac{105}{8 \cdot 14^2} = -1.83787\dots + 0.5776 + 0.06696\dots < -1.1933,
\end{equation}
the right-hand side of \eqref{eq:Hadamard-partial} is at most $\log|\gamma| - 1.1933 < \log|\gamma|$. The lemma states the weaker bound $\log|\gamma|$ because that is the form used later.
\end{proof}

\begin{lemma}[{\cite[Section 15.2, p.~389]{Titchmarsh1986}}]\label{lem:Ordinates14}
Every nontrivial zero $\rho = \beta + i\gamma$ of $\zeta(s)$ satisfies $|\gamma| \ge 14$.
\end{lemma}

The lowest positive ordinate is $14.13$ to two decimals.

\begin{lemma}[{\cite[Lemma 1, p.~743]{BPT2022}}]\label{lem:BPTN}
For all $T \ge 2\pi e$, the zero counting function $N(T)$ satisfies
\begin{equation}\label{eq:BPTN}
N(T) = \frac{T}{2\pi}\log\frac{T}{2\pi e} + \frac{7}{8} + Q(T),
\end{equation}
where
\begin{equation}\label{eq:BPTN-R}
|Q(T)| \le 0.137\log T + 0.443\log\log T + 1.588 + \frac{0.2}{T}.
\end{equation}
\end{lemma}

We use Lemma \ref{lem:BPTN} only for $T \ge 10^{13}$, through three consequences.

\begin{lemma}\label{lem:counts}
Let $10^{13} \le T \le t$. The number of ordinates with $T < |\gamma| \le t$ is at most
\begin{equation}\label{eq:count-between}
\frac{(t - T)}{\pi}\log\frac{t}{2\pi} + 2\log t,
\end{equation}
and
\begin{equation}\label{eq:head-tail}
\sum_{|\gamma| \le T} \log|\gamma| \le \frac{T\log^2 T}{\pi}, \qquad \sum_{|\gamma| > T} \frac{\log|\gamma|}{\gamma^2} \le \frac{1.028\log^2 T}{\pi T}.
\end{equation}
\end{lemma}

\begin{proof}
The derivative of $\frac{u}{2\pi}\log\frac{u}{2\pi e}$ is $\frac{1}{2\pi}\log\frac{u}{2\pi}$, which is increasing, so the main terms in \eqref{eq:BPTN} at $t$ and $T$ differ by at most $\frac{t - T}{2\pi}\log\frac{t}{2\pi}$. By \eqref{eq:BPTN-R},
\[
|Q(T)| + |Q(t)| \le 2(0.137\log t + 0.443\log\log t + 1.788) \le \log t,
\]
where the last step holds at $\log t = 29.8$, with the left side below $14.8$, and hence for all $t \ge 10^{13}$, since $\log 10^{13} > 29.8$ and the left side has the smaller derivative in $\log t$. Doubling for the two signs of $\gamma$ gives \eqref{eq:count-between}. In the same way the number of ordinates with $|\gamma| \le T$ is at most $\frac{T}{\pi}(\log T - \log 2\pi - 1) + \frac{7}{4} + \log T \le \frac{T\log T}{\pi}$, and each of them has $\log|\gamma| \le \log T$, which gives the first bound in \eqref{eq:head-tail}.

For the second, put $\phi(t) = (2\log t - 1)/t^3$, so that $\log g/g^2 = \int_g^\infty \phi(t)\,dt$. Summing over $|\gamma| > T$ and using \eqref{eq:count-between},
\[
\sum_{|\gamma| > T} \frac{\log|\gamma|}{\gamma^2} \le \int_T^\infty \left(\frac{t - T}{\pi}\log\frac{t}{2\pi} + 2\log t\right)\phi(t)\,dt .
\]
With $L = \log T$ and $a = \log 2\pi$, the integral equals
\[
\frac{L^2 + (5/2 - a)L + 11/4 - a}{\pi T} + \frac{2L^2 + L + 1/2}{T^2} .
\]
Here $1.8 < a$, the second fraction is at most $1/(\pi T)$, and $0.7L + 1.95 \le 0.028L^2$ for $L \ge 29.8$, so the sum is at most $1.028L^2/(\pi T)$.
\end{proof}

\begin{lemma}[{\cite[Theorem 10, Equation (6.3), p.~337]{Schoenfeld1976}}]\label{lem:SchoenfeldTheta}
Assume the Riemann Hypothesis. For every real $u \ge 599$,
\begin{equation}\label{eq:SchoenfeldTheta}
|\theta(u) - u| < \frac{\sqrt{u}\log^2 u}{8\pi}.
\end{equation}
In particular, for every real $u \ge 10^{16}$,
\begin{equation}\label{eq:theta-1e6}
|\theta(u) - u| \le 10^{-6} u.
\end{equation}
\end{lemma}

Inequality \eqref{eq:theta-1e6} follows from \eqref{eq:SchoenfeldTheta} because $u^{-1/2}\log^2 u$ is decreasing for $u > e^4$, and at $u = 10^{16}$ it equals $8\pi \cdot 5.4005\dots \cdot 10^{-7} < 8\pi \cdot 10^{-6}$.

\begin{lemma}[{\cite[p.~2033]{OSHP2014}}]\label{lem:GoldbachVerification}
Every even integer $2n$ in the range $4 \le 2n \le 4 \cdot 10^{18}$ is a sum of two primes.
\end{lemma}

\section{The mean square bound}

We bound the mean square on $[1, x]$ of a finite Dirichlet polynomial supported on nontrivial zeros of $\zeta(s)$.

\begin{lemma}\label{lem:smooth-mean-square}
Assume the Riemann Hypothesis. Let $\gamma_1, \dots, \gamma_m$ be a finite family of nontrivial zero ordinates of $\zeta(s)$, let $c_1, \dots, c_m \in \mathbb{C}$, and set
\begin{equation}\label{eq:P-def}
P(y) = \sum_{i=1}^m c_i y^{1/2 + i\gamma_i}.
\end{equation}
For every $x \ge 1$,
\begin{equation}\label{eq:P-L2-bound}
\int_1^x |P(y)|^2 \, dy \le x^2 \sum_{i=1}^m |c_i|^2 \sum_{j=1}^m \frac{4}{4 + (\gamma_i - \gamma_j)^2} \le x^2 \sum_{i=1}^m |c_i|^2 \log|\gamma_i|.
\end{equation}
\end{lemma}

\begin{proof}
Define $W(u) = \min(1, u^{-4})$ for $u > 0$. Since $W(u) \ge 0$ for all $u > 0$ and $W(y/x) = 1$ for $1 \le y \le x$, the substitution $y = xu$ gives
\begin{align}
\int_1^x |P(y)|^2 \, dy &\le \int_0^\infty |P(y)|^2 W(y/x) \, dy \nonumber\\
&= x^2 \sum_{i=1}^m \sum_{j=1}^m c_i \overline{c_j} x^{i(\gamma_i - \gamma_j)} \int_0^\infty u^{1 + i(\gamma_i - \gamma_j)} W(u) \, du.\label{eq:P-W-expand}
\end{align}
For any $\Delta \in \mathbb{R}$, splitting the integral at $u = 1$ yields
\begin{equation}\label{eq:W-Mellin}
\int_0^\infty u^{1 + i\Delta} W(u) \, du = \int_0^1 u^{1 + i\Delta} \, du + \int_1^\infty u^{-3 + i\Delta} \, du = \frac{1}{2 + i\Delta} + \frac{1}{2 - i\Delta} = \frac{4}{4 + \Delta^2}.
\end{equation}
Since $\frac{4}{4 + (\gamma_i - \gamma_j)^2} > 0$ is symmetric in $i$ and $j$, applying $\bigl|c_i \overline{c_j} x^{i(\gamma_i - \gamma_j)}\bigr| \le \frac{1}{2}(|c_i|^2 + |c_j|^2)$ in \eqref{eq:P-W-expand} gives the first inequality in \eqref{eq:P-L2-bound}. Applying Lemma \ref{lem:HadamardK} to the inner sum over $j$ gives the second inequality.
\end{proof}

We next bound the diagonal sum $\sum_\gamma |c_\delta(\gamma)|^2 \log|\gamma|$.

\begin{lemma}\label{lem:diag}
Assume the Riemann Hypothesis. For every $\delta$ in the range $0 < \delta \le 10^{-13}$,
\begin{equation}\label{eq:diag-bound}
\sum_{\gamma} |c_\delta(\gamma)|^2 \log|\gamma| \le 1.0068 \, \delta \log^2\!\left(\frac{2.0001}{\delta}\right).
\end{equation}
\end{lemma}

\begin{proof}
Write $\ell = \log(1/\delta)$, so $\ell \ge 29.8$, and
\[
S_2 = \delta\ell^2, \qquad S_1 = \delta\ell, \qquad S_0 = \delta, \qquad S_* = \delta^2(\ell + 5)^2 .
\]
We bound the sum by a combination of these four quantities. We use the scaled variable $v = \delta|\gamma|$ and the phase $t = |\gamma|\log(1+\delta)$. Since $\delta(1 - 10^{-13}) \le \log(1+\delta) \le \delta$, we have $(1 - 10^{-13})v \le t \le v$.

\emph{Step 1: the size of $c_\delta(\gamma)$.} From \eqref{eq:cdelta-def},
\begin{equation}\label{eq:cdelta-exact}
|c_\delta(\gamma)|^2 = \frac{(\sqrt{1+\delta} - 1)^2 + 2\sqrt{1+\delta}\,(1 - \cos t)}{1/4 + \gamma^2} \le \frac{\delta^2/4 + (2 + \delta)(1 - \cos t)}{\gamma^2}.
\end{equation}
We also have $|c_\delta(\gamma)| \le \delta$, because $c_\delta(\gamma) = \int_1^{1+\delta} u^{-1/2 + i\gamma}\,du$, and $|c_\delta(\gamma)| \le (\sqrt{1+\delta} + 1)/|\gamma|$, whose square is at most $4.00041/\gamma^2$. For all real $s$, Taylor's formula gives
\begin{equation}\label{eq:cos-taylor6}
1 - \cos s \le \frac{s^2}{2} - \frac{s^4}{24} + \frac{s^6}{720}, \qquad 1 + \cos s \le 2 - \frac{s^2}{2} + \frac{s^4}{24}.
\end{equation}

\emph{Step 2: one piece.} Let $0 < a < b$ with $a/\delta \ge 10^{13}$, let $\log b \le \lambda$ and $0 \le \lambda \le 7$, and suppose that $|c_\delta(\gamma)|^2 \le q\delta^2$ whenever $a < v \le b$. Put $\kappa = 2$ if $\lambda \le 5$ and $\kappa = 2.24$ otherwise. Then
\begin{equation}\label{eq:piece-bound}
\sum_{a < v \le b} |c_\delta(\gamma)|^2 \log|\gamma| \le 0.31831\, q (b - a)\bigl(S_2 + (2\lambda - 1.8)S_1 + (\lambda^2 - 1.8\lambda)S_0\bigr) + \kappa q S_*.
\end{equation}
To see this, note that $\log|\gamma| \le \ell + \lambda$ on the piece. By \eqref{eq:count-between} with $T = a/\delta$ and $t = b/\delta$, and since $\log 2\pi > 1.8$ and $1/\pi < 0.31831$, the piece holds at most $0.31831\,\frac{b - a}{\delta}(\ell + \lambda - 1.8) + 2(\ell + \lambda)$ ordinates. Multiplying by $q\delta^2(\ell + \lambda)$ gives \eqref{eq:piece-bound}, because $(\ell + \lambda)^2$ is at most $(\ell + 5)^2$ if $\lambda \le 5$ and at most $1.12(\ell + 5)^2$ if $\lambda \le 7$.

\emph{Step 3: the choice of $q$ and $\lambda$.} On a piece $a < v \le b$ we have $a' < t \le b$ with $a' = (1 - 10^{-13})a$. We use two admissible values of $q$. The first, for use near $v = 0$, divides the first inequality of \eqref{eq:cos-taylor6} by $s^2$ and uses $t \le \delta|\gamma|$ and $|\gamma| \ge 10^{13}$:
\begin{equation}\label{eq:q-norm}
q = 2(1 + 10^{-13})\left(\frac{1}{2} - \frac{a'^2}{24} + \frac{b^4}{720}\right) + 10^{-26}.
\end{equation}
The second, for $a \ge 1$, uses $|\gamma| > a/\delta$ in \eqref{eq:cdelta-exact}:
\begin{equation}\label{eq:pt-raw-Q}
q = \frac{2(1 + 10^{-13})\,\mu + 10^{-26}}{a^2}, \qquad \mu \ge \max_{a' \le t \le b}(1 - \cos t).
\end{equation}
For $\mu$ we may take $2$, or the following. Let $k$ be an integer and let $r_1 \le |t - k\pi| \le r_2$ on $[a', b]$. If $k$ is even, take $\mu = r_2^2/2 - r_1^4/24 + r_2^6/720$; if $k$ is odd, take $\mu = 2 - r_1^2/2 + r_2^4/24$. Both are \eqref{eq:cos-taylor6} at $s = t - k\pi$. The numbers $r_1$ and $r_2$ are computed from $3.141592 < \pi < 3.141593$. On each piece we use the smallest of these values of $q$ with $k\pi$ a multiple of $\pi$ next to the piece, rounded up to seven decimals. For $\lambda$ we take $0$ if $b \le 1$, and otherwise the minimum over integers $j \ge 0$ of $0.6931471808\,j + 2^{-j}b - 1$, which is at least $\log b$ because $\log 2 < 0.6931471808$ and $\log z \le z - 1$.

\emph{Step 4: the pieces.} We cut the range $v > 1$ as follows. On $(1, 139.984375]$ the endpoints are $e_0 = 1$ and
\begin{equation}\label{eq:grid}
e_{k+1} = \min\left(e_k + \frac{\lceil 1024 \cdot 0.0022\, e_k\rceil}{1024},\ 139.984375\right),
\end{equation}
so the relative width is $0.0022$ rounded up to a multiple of $1/1024$; this gives $2161$ pieces. The range $(139.984375, 599.734375]$ is cut into $1226$ equal pieces of length $3/8$. On the tail $v > 599.734375$ we use $|c_\delta(\gamma)|^2 \le 4.00041/\gamma^2$ and the second bound of \eqref{eq:head-tail}, with $T = 599.734375/\delta$ and $\log T \le \ell + 6.409681$. When $\delta \le 2^{-188}$ we also cut the range $(10^{-20}, 1]$ of $v$ at the points $j/64$, which gives $64$ pieces with $q$ from \eqref{eq:q-norm}. There $a/\delta \ge 10^{-20} \cdot 2^{188} > 10^{13}$, as Step 2 requires. Each contribution is a combination of $S_2, S_1, S_0, S_*$ with rational coefficients, and Table \ref{tab:diag-ranges} gives upper bounds for the sums, checked in exact rational arithmetic. In its last row we take $\kappa = 2.24$ for all $64$ pieces, which is more than Step 2 requires. Table \ref{tab:pieces} shows three of the pieces.

\emph{Step 5: the case $2^{-188} < \delta \le 10^{-13}$.} On $v \le 1$ we use $|c_\delta(\gamma)| \le \delta$ and the first bound of \eqref{eq:head-tail} with $T = 1/\delta$, which gives at most $\delta\ell^2/\pi \le 0.31831\,S_2$. Adding the other ranges in Table \ref{tab:diag-ranges}, the whole sum is at most
\begin{equation}\label{eq:case1}
1.01498\,S_2 + 0.29466\,S_1 + 0.11276\,S_0 + 786\,S_* .
\end{equation}
Since $\delta(\ell + 5)^2 \le 10^{-5}$ for $\delta \le 10^{-13}$, we have $S_* \le 10^{-5}S_0$. Also $\log 2.0001 > 0.6931$, so
\begin{equation}\label{eq:target}
\delta\log^2\!\left(\frac{2.0001}{\delta}\right) \ge S_2 + 1.3862\,S_1 + 0.4803\,S_0 .
\end{equation}
Therefore $1.0068\,\delta\log^2(2.0001/\delta)$ minus \eqref{eq:case1} is at least $\delta$ times
\[
-0.00818\,\ell^2 + 1.10096\,\ell + 0.36294 .
\]
This is concave in $\ell$, and $29.8 \le \ell \le 188\log 2 < 130.312$. At the two ends it is more than $25$ and more than $4.9$, so it is positive.

\emph{Step 6: the case $\delta \le 2^{-188}$.} On $v \le 10^{-20}$ the argument of Step 5 gives at most $0.31831 \cdot 10^{-20}S_2$. With the $64$ pieces and the range $v > 1$, the whole sum is at most
\begin{equation}\label{eq:case2}
1.00652\,S_2 - 0.26308\,S_1 + 0.11276\,S_0 + 925\,S_* ,
\end{equation}
and by \eqref{eq:target} and $S_* \le 10^{-5}S_0$ this is less than $1.0068\,\delta\log^2(2.0001/\delta)$, coefficient by coefficient.
\end{proof}

\begin{table}[ht]
\centering
\caption{Upper bounds for the contributions to \eqref{eq:diag-bound}, in the scaled variable $v = \delta|\gamma|$. The last two rows are used only for $\delta \le 2^{-188}$, in place of the first.}\label{tab:diag-ranges}
\small
\begin{tabular}{@{}lrllll@{}}
\toprule
Range & Pieces & $S_2$ & $S_1$ & $S_0$ & $S_*$ \\
\midrule
$v \le 1$ & none & $0.31831$ & $0$ & $0$ & $0$ \\
$1 < v \le 139.984375$ & $2161$ & $0.690305$ & $0.228219$ & $-0.062974$ & $784.95$ \\
$139.984375 < v \le 599.734375$ & $1226$ & $0.004165$ & $0.038457$ & $0.086055$ & $0.0782$ \\
$v > 599.734375$ & none & $0.002183$ & $0.027981$ & $0.089674$ & $0$ \\
\midrule
$v \le 10^{-20}$ & none & $10^{-20}$ & $0$ & $0$ & $0$ \\
$10^{-20} < v \le 1$ & $64$ & $0.309859$ & $-0.557744$ & $0$ & $139.56$ \\
\bottomrule
\end{tabular}
\end{table}

\begin{table}[ht]
\centering
\caption{Three of the $2161$ pieces of $1 < v \le 139.984375$.}\label{tab:pieces}
\small
\begin{tabular}{@{}lllll@{}}
\toprule
$a$ & $b$ & $q$ & $\lambda$ & Source of $q$ \\
\midrule
$1$ & $1.0029296875$ & $0.9194772$ & $0.0029296875$ & \eqref{eq:q-norm} \\
$5.67578125$ & $5.6884765625$ & $0.0111334$ & $1.7905011127125$ & \eqref{eq:pt-raw-Q}, $k = 2$ \\
$139.6982421875$ & $139.984375$ & $0.0001399$ & $4.9456581952875$ & \eqref{eq:pt-raw-Q}, $k = 45$ \\
\bottomrule
\end{tabular}
\end{table}

Combining Lemma \ref{lem:ExplicitA}, Lemma \ref{lem:smooth-mean-square}, and Lemma \ref{lem:diag} by Fatou's lemma yields the short interval mean square bound.

\begin{proposition}\label{prop:Jpsi}
Assume the Riemann Hypothesis. For all $x \ge 10^{13}$ and $0 < \delta \le 10^{-13}$,
\begin{equation}\label{eq:Jpsi-bound}
J_\psi(x, \delta) \le J \, \delta \log^2\!\left(\frac{2.0001}{\delta}\right) x^2, \qquad J = 1.0069.
\end{equation}
\end{proposition}

\begin{proof}
Write $V(y) = \psi((1+\delta)y) - \psi(y) - \delta y$ and let
\begin{equation}\label{eq:By-def}
B(y) = \frac{1}{2}\log\frac{1 - y^{-2}}{1 - ((1+\delta)y)^{-2}}
\end{equation}
be the secondary term of Lemma \ref{lem:ExplicitA}, so $V(y) - B(y)$ is minus the sum over zeros. By Lemma \ref{lem:ExplicitA} the truncated sums converge almost everywhere on $[2, x]$, with limit $-(V - B)$. The mean square of each truncated sum satisfies the bound of Lemmas \ref{lem:smooth-mean-square} and \ref{lem:diag}, so Fatou's lemma gives
\begin{equation}\label{eq:PT-limit}
\int_2^x \bigl(V(y) - B(y)\bigr)^2 \, dy \le 1.0068 \, \delta \log^2\!\left(\frac{2.0001}{\delta}\right) x^2.
\end{equation}
Since $\frac{1}{2}\log(1 - u^{-2})$ has derivative $1/(u(u^2 - 1))$, for $y \ge 2$ we have $|B(y)| = \int_y^{(1+\delta)y} \frac{du}{u(u^2 - 1)} \le \frac{\delta}{y^2 - 1} \le \delta$, so $\int_2^x B(y)^2 \, dy \le \delta^2 x$. Applying $(f + g)^2 \le (1 + \epsilon)f^2 + (1 + 1/\epsilon)g^2$ with $\epsilon = 10^{-5}$, and writing $L = \log(2.0001/\delta)$, we get
\begin{equation}\label{eq:V-int-2-x}
\int_2^x V(y)^2 \, dy \le (1 + 10^{-5}) \cdot 1.0068 \, \delta L^2 x^2 + (1 + 10^5)\delta^2 x.
\end{equation}
On $[1, 2]$, since $\psi(y) = 0$ for $y < 2$, the difference $\psi((1+\delta)y) - \psi(y)$ is nonzero only for $y \in [2/(1+\delta), 2)$, an interval of length at most $2\delta$, where it is at most $\log 2$. Since $(f - g)^2 \le f^2 + g^2$ for $f, g \ge 0$, we get $\int_1^2 V(y)^2 \, dy \le 2\delta(\log 2)^2 + \frac{7}{3}\delta^2 \le 3\delta$. For $x \ge 10^{13}$ and $0 < \delta \le 10^{-13}$, we have $L \ge \log(2 \cdot 10^{13}) > 30$. Dividing by $\delta L^2 x^2$, the first term is $1.0068(1 + 10^{-5}) < 1.006811$, the second term is less than $10^{-20}$, and the third is less than $10^{-28}$. The sum is below $1.0069$, so $J_\psi(x, \delta) \le 1.0069 \, \delta L^2 x^2$.
\end{proof}

We now pass from $J_\psi(X, \delta)$ to $J_\theta(X, \delta)$.

\begin{lemma}\label{lem:transfer}
Let $X \ge 5 \cdot 10^{17}$ and $0 < \delta \le 10^{-13}$ satisfy $\delta \sqrt{X} < 1$. If $J_\psi(X, \delta) \le J \delta \log^2(2.0001/\delta) X^2$, then
\begin{equation}\label{eq:Jtheta-bound}
J_\theta(X, \delta) \le c \, \delta \log^2\!\left(\frac{2.0001}{\delta}\right) X^2, \qquad c = 1.001 J + 0.0019.
\end{equation}
\end{lemma}

\begin{proof}
Write $D(y) = (\psi - \theta)((1+\delta)y) - (\psi - \theta)(y) \ge 0$ and let $V(y)$ be as in the proof of Proposition \ref{prop:Jpsi}, so $\theta((1+\delta)y) - \theta(y) - \delta y = V(y) - D(y)$. Since $(V - D)^2 \le 1.001V^2 + 1001D^2$, we have
\[
J_\theta(X, \delta) \le 1.001 J_\psi(X, \delta) + 1001 \int_1^X D(y)^2 \, dy .
\]
It remains to bound the last integral. Put $Z = (1+\delta)X$.

Let $1 \le y \le X$, so $\delta\sqrt{y} < 1$. By definition, $D(y)$ is the sum over integers $k \ge 2$ of $\log p$ over primes $p$ with $p^k \in (y, (1+\delta)y]$, that is, with $p \in (y^{1/k}, ((1+\delta)y)^{1/k}]$. This interval has length at most $\delta y^{1/k}/k \le \frac{1}{2}\delta\sqrt{y} < 1$, so it holds at most one prime. Only $k$ with $2^k \le (1+\delta)y$ contribute, at most $\log Z/\log 2$ values of $k$, and each gives $\log p \le \log Z$. So $D(y) \le \log^2 Z/\log 2$.

Next, $\int_1^X D(y)\,dy$ is a sum over prime powers $p^k \le Z$ with $k \ge 2$ of $\log p$ times the length of the set of $y$ with $y < p^k \le (1+\delta)y$. That length is at most $\delta p^k/(1+\delta) \le \delta X$, so $\int_1^X D(y)\,dy \le \delta X (\psi - \theta)(Z)$. For $u \ge 1$ we have
\[
(\psi - \theta)(u) = \sum_{p \le \sqrt{u}} (\lfloor \log u/\log p \rfloor - 1)\log p \le \sqrt{u}\log u,
\]
because at most $\sqrt{u}$ primes occur. Multiplying the pointwise bound by the integral bound gives
\[
1001 \int_1^X D(y)^2 \, dy \le \frac{1001}{\log 2} \, \delta X \sqrt{Z}\,\log^3 Z .
\]
The function $\log^3 X/\sqrt{X}$ decreases for $X \ge 5 \cdot 10^{17}$, and $\log(2.0001/\delta)$ is least at $\delta = 10^{-13}$. At these two values $\frac{1001}{\log 2}\sqrt{Z}\log^3 Z/X < 0.14$, while $0.0019\log^2(2.0001/\delta) > 1.78$. So the right side is at most $0.0019\,\delta\log^2(2.0001/\delta)X^2$, which proves \eqref{eq:Jtheta-bound}.
\end{proof}

With $J = 1.0069$ from Proposition \ref{prop:Jpsi}, Lemma \ref{lem:transfer} holds with $c = 1.0098069$.

\section{The bilinear argument}\label{sec:bilinear}

To prove Theorem \ref{thm:main}, we split the range of $x$ at $2 \cdot 10^{18}$. For $3 \le x \le 2 \cdot 10^{18}$, the interval length satisfies $4.45\log^2 x \ge 4.45\log^2 3 > 5.36$, so $(x, x + 4.45\log^2 x)$ contains an even integer $2n$ in $[6, 4 \cdot 10^{18}]$. By Lemma \ref{lem:GoldbachVerification} it is a sum of two primes, and both are odd since $2n \ge 6$. The analytic argument runs for $x \ge 1.1 \cdot 10^{18}$, where $\log x \ge 41$. The two ranges overlap, so every $x \ge 3$ is covered, and all $x$ with $3 \le x < 1.1 \cdot 10^{18}$ are handled by Lemma \ref{lem:GoldbachVerification} alone, with no analytic input.

Let $x \ge 1.1 \cdot 10^{18}$ and fix $H$ with $4 \le H \le 61.5$. Put $h = H\log^2 x$ and $\delta = h/x$, so $0 < \delta \le 10^{-13}$ and $\delta\sqrt{x} < 1$. Let
\begin{equation}\label{eq:AE-def}
A(t) = \theta((1+\delta)t) - \theta(t), \qquad E(t) = A(t) - \delta t.
\end{equation}
We adapt the argument of K\'atai and of Montgomery and Vaughan, as presented by Goldston \cite[p.~285]{Goldston1990}, replacing intervals of length $h/2$ by intervals of length proportional to their left endpoint. If no Goldbach number lies in $(x, x + h]$, then for every $t \in [x/64, x/2]$ the intervals $(t, (1+\delta)t]$ and $(x - t, (1+\delta)(x - t)]$ cannot both contain a prime: the primes would be odd, since $t \ge x/64 > 10^{16}$, and their sum would lie in $(x, x + h]$. Hence
\begin{equation}\label{eq:AA-zero}
A(t) A(x - t) = 0 \qquad \text{for all } t \in [x/64, x/2].
\end{equation}
We weight \eqref{eq:AA-zero} by the continuous piecewise linear function
\begin{equation}\label{eq:phi-weight}
\varphi(t) = \begin{cases}
\dfrac{11t}{5x}, & \dfrac{x}{64} \le t \le \dfrac{5x}{11}, \\[8pt]
1, & \dfrac{5x}{11} \le t \le \dfrac{x}{2}.
\end{cases}
\end{equation}
Substituting $A(t) = \delta t + E(t)$ and $A(x - t) = \delta(x - t) + E(x - t)$ into $0 = \int_{x/64}^{x/2} \varphi(t) A(t) A(x - t) \, dt$ gives the weighted identity
\begin{equation}\label{eq:bilinear-identity}
\delta^2 \int_{x/64}^{x/2} \varphi(t) t(x - t) \, dt + \delta \int_{x/64}^{x/2} \varphi(t)\bigl(t E(x - t) + (x - t) E(t)\bigr) \, dt = -\int_{x/64}^{x/2} \varphi(t) E(t) E(x - t) \, dt.
\end{equation}

By the arithmetic-geometric mean inequality, for every $t \in [x/64, x/2]$ we have
\begin{equation}\label{eq:AM-GM}
\bigl|\varphi(t) E(t) E(x - t)\bigr| \le \frac{1}{2} E(t)^2 + \frac{1}{2}\varphi(t)^2 E(x - t)^2.
\end{equation}
Integrating \eqref{eq:AM-GM} over $t \in [x/64, x/2]$ and substituting $u = x - t$ in the second term yields
\begin{equation}\label{eq:quadratic-weight-int}
\int_{x/64}^{x/2} \bigl|\varphi(t) E(t) E(x - t)\bigr| \, dt \le \int_{x/64}^{63x/64} w(u) E(u)^2 \, du,
\end{equation}
where the combined weight $w(u)$ on $[x/64, 63x/64]$ is
\begin{equation}\label{eq:w-def}
w(u) = \begin{cases}
\dfrac{1}{2}, & \dfrac{x}{64} \le u \le \dfrac{6x}{11}, \\[8pt]
\dfrac{121}{50}\left(1 - \dfrac{u}{x}\right)^2, & \dfrac{6x}{11} \le u \le \dfrac{63x}{64}.
\end{cases}
\end{equation}
The first term of \eqref{eq:AM-GM} contributes $1/2$ on $[x/64, x/2]$. The second contributes $\frac{1}{2}\varphi(x - u)^2$ on $[x/2, 63x/64]$, and this is $1/2$ for $u \le 6x/11$ and $\frac{121}{50}(1 - u/x)^2$ for $u \ge 6x/11$. At the junction $u = 6x/11$, both expressions in \eqref{eq:w-def} equal $1/2$. Thus $w(u)$ is positive, continuous, and nonincreasing on $[x/64, 63x/64]$. This is why $\varphi$ rises linearly: Abel summation against \eqref{eq:Jtheta-bound} needs a monotone weight, and the linear rise lowers the weight on large $u$, where that bound is largest. Figure \ref{fig:weights} shows both weights.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[x=8cm,y=2.8cm]
\draw[->] (0,0) -- (1.06,0) node[right] {\small $u/x$};
\draw[->] (0,0) -- (0,1.12);
\draw (0.4545,0.02) -- (0.4545,-0.02) node[below left] {\small $\frac{5}{11}$};
\draw (0.5,0.02) -- (0.5,-0.02) node[below] {\small $\frac12$};
\draw (0.5455,0.02) -- (0.5455,-0.02) node[below right] {\small $\frac{6}{11}$};
\draw (0.9844,0.02) -- (0.9844,-0.02) node[below] {\small $\frac{63}{64}$};
\draw (0.006,0.5) -- (-0.006,0.5) node[left] {\small $\frac12$};
\draw (0.006,1) -- (-0.006,1) node[left] {\small $1$};
\draw[thick,dashed] (0.0156,0.0344) -- (0.4545,1) -- (0.5,1) node[right] {\small $\varphi$};
\draw[thick] (0.0156,0.5) -- (0.5455,0.5);
\draw[thick,domain=0.5455:0.9844,samples=40] plot (\x,{2.42*(1-\x)*(1-\x)});
\node at (0.70,0.36) {\small $w$};
\end{tikzpicture}
\caption{The weight $\varphi$ of \eqref{eq:phi-weight} on $[x/64, x/2]$ (dashed) and the weight $w$ of \eqref{eq:w-def} on $[x/64, 63x/64]$ (solid).}\label{fig:weights}
\end{figure}

\begin{proof}[Proof of Theorem \ref{thm:main}]
Assume $x \ge 1.1 \cdot 10^{18}$, fix $H$ with $4 \le H \le 61.5$, put $h = H\log^2 x$ and $\delta = h/x$, and suppose that no Goldbach number lies in $(x, x + h]$. Evaluating the main term on the left-hand side of \eqref{eq:bilinear-identity} with $\varphi(t)$ from \eqref{eq:phi-weight} gives $\delta^2 x^3 M$, where
\begin{align}
M &= \frac{11}{5}\left[\frac{(5/11)^3 - (1/64)^3}{3} - \frac{(5/11)^4 - (1/64)^4}{4}\right] + \left[\frac{(1/2)^2 - (5/11)^2}{2} - \frac{(1/2)^3 - (5/11)^3}{3}\right] \nonumber\\
&= 0.0567215028\dots\label{eq:M-def}
\end{align}
To bound the cross terms in \eqref{eq:bilinear-identity}, write $R(u) = \theta(u) - u$, so $E(u) = R((1+\delta)u) - R(u)$. Substituting $u = x - t$ in $\int_{x/64}^{x/2} \varphi(t) t E(x - t)\,dt$ splits the cross-term integral into four smooth pieces; the first two are written in the variable $t$ and the last two in $u = x - t$: $[x/64, 5x/11]$ with weight $\frac{11}{10} \cdot \frac{2}{x}t(x - t)$, $[5x/11, x/2]$ with weight $x - t$, $[6x/11, 63x/64]$ with weight $\frac{11}{10} \cdot \frac{2}{x}(x - u)^2$, and $[x/2, 6x/11]$ with weight $x - u$. Let $g$ be one of these weights without the factor $\frac{11}{10}$. On a piece $[ax, bx]$, the substitution $v = (1+\delta)u$ in the term with $R((1+\delta)u)$ gives
\begin{equation}\label{eq:cross-parts}
\begin{aligned}
\int_{ax}^{bx} g(u) E(u)\,du &= \int_{ax}^{bx} \left(\frac{1}{1+\delta}g\!\left(\frac{v}{1+\delta}\right) - g(v)\right) R(v)\,dv \\
&\quad + \left(\int_{bx}^{(1+\delta)bx} - \int_{ax}^{(1+\delta)ax}\right) \frac{1}{1+\delta}g\!\left(\frac{v}{1+\delta}\right) R(v)\,dv.
\end{aligned}
\end{equation}
Since $1 - (1+\delta)^{-k} \le k\delta$ for $k = 1, 2, 3$, the factor $\bigl|\frac{1}{1+\delta}g(\frac{v}{1+\delta}) - g(v)\bigr|$ is bounded for $0 < v \le x$ by $2(2 + 3)\delta x = 10\delta x$ for $\frac{2}{x}v(x - v)$, by $(1 + 2)\delta x = 3\delta x$ for $x - v$, and by $2(1 + 4 + 3)\delta x = 16\delta x$ for $\frac{2}{x}(x - v)^2$. Each $g$ satisfies $0 \le g \le x$ on its piece, which bounds the boundary integrals. Since $u \ge x/64 > 10^{16}$ throughout all four intervals, Lemma \ref{lem:SchoenfeldTheta} gives $|R(v)| \le 10^{-6} v \le 10^{-6} x$ on $[ax, bx]$, of length $(b - a)x$, and $|R(v)| \le 10^{-6}(1+\delta)x \le 2 \cdot 10^{-6} x$ on the boundary intervals $[bx, (1+\delta)bx]$ and $[ax, (1+\delta)ax]$, of lengths $\delta b x$ and $\delta a x$. Summing the four bounds shows that the left-hand side of \eqref{eq:bilinear-identity} is at least $\delta^2 x^3(M - K)$, where
\begin{align}
K &= \frac{1}{10^6}\Biggl[\frac{11}{10}\biggl(10\Bigl(\frac{5}{11} - \frac{1}{64}\Bigr) + 2\cdot\frac{5}{11} + \frac{2}{64}\biggr) + \biggl(3\Bigl(\frac{1}{2} - \frac{5}{11}\Bigr) + 1 + 2\cdot\frac{5}{11}\biggr) \nonumber\\
&\qquad\quad + \frac{11}{10}\biggl(16\Bigl(\frac{63}{64} - \frac{6}{11}\Bigr) + 2\cdot\frac{63}{64} + 2\cdot\frac{6}{11}\biggr) + \biggl(3\Bigl(\frac{6}{11} - \frac{1}{2}\Bigr) + 2\cdot\frac{6}{11} + 1\biggr)\Biggr] \nonumber\\
&= \frac{1}{10^6}\left(\frac{469}{80} + \frac{45}{22} + \frac{3549}{320} + \frac{49}{22}\right) = 2.122585\dots \cdot 10^{-5} < 2.1226 \cdot 10^{-5}.\label{eq:K-def}
\end{align}

To bound the right-hand side of \eqref{eq:quadratic-weight-int}, take $256$ equal steps
\begin{equation}\label{eq:sj-wj-def}
s_j = \frac{6}{11} + \frac{309j}{180224}, \qquad w_j = \frac{121}{50}(1 - s_j)^2 \qquad \text{for } j = 0, \dots, 256,
\end{equation}
so $s_0 = 6/11$, $s_{256} = 63/64$, and $w_0 = 1/2$. The weight $w(u)$ in \eqref{eq:w-def} is $1/2$ on $[x/64, 6x/11]$ and at most $w_j$ on $[s_j x, s_{j+1} x]$. Since $s_j x \ge (6/11)x \ge 6 \cdot 10^{17} > 5 \cdot 10^{17}$, the bound \eqref{eq:Jtheta-bound} applies at $X = s_j x$ and gives $\int_1^{s_j x} E(u)^2 \, du \le c \, \delta \log^2(2.0001/\delta) s_j^2 x^2$. As $w$ is nonincreasing, Abel summation bounds the right-hand side of \eqref{eq:quadratic-weight-int} by $c \, \delta \log^2(2.0001/\delta) x^2 U$, where
\begin{equation}\label{eq:U-def}
U = \sum_{j=1}^{255} (w_{j-1} - w_j) s_j^2 + w_{255} s_{256}^2 = 0.2492140\dots < 0.24922.
\end{equation}

Since $h \ge 2.0001$, we have $\log(2.0001/\delta) \le \log x$. Using $\delta = H\log^2 x / x$ and dividing by $\delta x^2 \log^2 x$, no Goldbach number in $(x, x + h]$ forces $H(M - K) \le c \cdot 0.24922$. Thus it is enough that
\begin{equation}\label{eq:H-criterion}
(1.001 J + 0.0019) \cdot 0.24922 < H(M - K).
\end{equation}
With $J = 1.0069$ from Proposition \ref{prop:Jpsi}, the left-hand side of \eqref{eq:H-criterion} is $0.25166\dots$, and $H = 4.44$ gives right-hand side $0.25174\dots$. This gives a Goldbach number $n$ with $x < n \le x + 4.44\log^2 x$, which lies in $(x, x + 4.45\log^2 x)$.
\end{proof}

\section{The size of the constant}

By \eqref{eq:H-criterion}, with $U$ itself in place of its upper bound $0.24922$, the method gives every $H > H_{\min} = c\,U/(M - K)$, so $H_{\min}$ is proportional to $c = 1.001J + 0.0019$, and the mean square constant $J$ is the main limiting input. Table \ref{tab:constants} collects the constants.

\begin{table}[ht]
\centering
\caption{Constants in the proof of Theorem \ref{thm:main}.}\label{tab:constants}
\small
\begin{tabular}{@{}lll@{}}
\toprule
Quantity & Value & Where \\
\midrule
Diagonal constant & $1.0068$ & \eqref{eq:diag-bound} \\
Mean square constant $J$ & $1.0069$ & \eqref{eq:Jpsi-bound} \\
Transfer constant $c$ & $1.0098069$ & \eqref{eq:Jtheta-bound} \\
Main term constant $M$ & $0.0567215028\dots$ & \eqref{eq:M-def} \\
Cross-term constant $K$ & $< 2.1226 \cdot 10^{-5}$ & \eqref{eq:K-def} \\
Abel constant $U$, $256$ steps & $0.2492140\dots$ & \eqref{eq:U-def} \\
$H_{\min} = c\,U/(M - K)$ & $4.43839\dots$ & $H = 4.44$ is used \\
\bottomrule
\end{tabular}
\end{table}

The number of Abel steps matters little. As it grows, $U$ decreases to
\[
\frac{121}{25}\int_{6/11}^{63/64} (1 - s)s^2\,ds + \frac{121}{50}\left(\frac{1}{64}\right)^2\left(\frac{63}{64}\right)^2 = 0.2486165\dots,
\]
for which $H_{\min} = 4.4278$. With $128$ steps $H_{\min} = 4.4491$, just below $4.45$; with $256$ steps it is $4.4384$, which leaves room for $H = 4.44$.

The diagonal coefficient cannot go below $1$ in this method. To see this, fix $0 < a < b$ and let $\delta \to 0$. Uniformly for $a < v \le b$, where $v = \delta|\gamma|$, we have $\log|\gamma| = (1 + o(1))\log(1/\delta)$ and, by \eqref{eq:cdelta-exact}, $|c_\delta(\gamma)|^2 = \delta^2\bigl(2(1 - \cos v)v^{-2} + o(1)\bigr)$. By Lemma \ref{lem:BPTN}, each fixed interval $(a', b'] \subset (a, b]$ contains $(1 + o(1))(b' - a')\log(1/\delta)/(\pi\delta)$ of the values $v$, over the ordinates of both signs. Splitting $(a, b]$ into finitely many short intervals and refining the partition, we get
\[
\liminf_{\delta \to 0} \frac{\sum_{\gamma} |c_\delta(\gamma)|^2 \log|\gamma|}{\delta \log^2(1/\delta)} \ge \frac{1}{\pi}\int_a^b \frac{2(1 - \cos v)}{v^2}\,dv .
\]
As $a \to 0$ and $b \to \infty$ the right-hand side tends to $1$, since $\int_0^\infty 2(1 - \cos v)v^{-2}\,dv = \pi$.

With $J = c = 1$ and the limiting value of $U$, the weight $\varphi$ would give $H_{\min} = 4.385$, so $4.45$ is within $1.5$ percent of what this weight can give. The smaller constant of \cite{Hubbard219} comes from other weights. Under the Riemann Hypothesis together with a form of Montgomery's pair correlation conjecture \cite{Montgomery1973}, Goldston \cite{Goldston1990} already reaches the length $(2 + \epsilon)\log x$ for all sufficiently large $x$.

\section{Verification}\label{sec:verification}

Theorem \ref{thm:main} is checked in Lean 4 with Mathlib as the theorem \texttt{goldbach\_\allowbreak 445\_\allowbreak hsw\_\allowbreak gZ} in the file \texttt{LeanLab/\allowbreak Routes/\allowbreak U1508Compose445.\allowbreak lean}. The Lean theorem assumes the Riemann Hypothesis and takes the seven inputs of Table \ref{tab:hypotheses} as hypotheses; none is declared as an axiom. The check is therefore conditional on these inputs.

\begin{table}[ht]
\centering
\caption{The seven hypotheses of the Lean theorem, for the ordinates of both signs.}\label{tab:hypotheses}
\footnotesize
\begin{tabular}{@{}p{0.21\textwidth}p{0.36\textwidth}p{0.36\textwidth}@{}}
\toprule
Lean hypothesis & Statement & Source \\
\midrule
\texttt{ExplicitA} & \eqref{eq:ExplicitA}, for $0 < \delta \le 10^{-13}$ and almost every $y \ge 2$, under the Riemann Hypothesis & \cite[(12.1), p.~397; Theorem 12.5, p.~400]{MV2007} \\
\texttt{HadamardK} & \eqref{eq:HadamardK}, under the Riemann Hypothesis & Proved here as Lemma \ref{lem:HadamardK}, from \cite[Corollary 10.14, p.~349]{MV2007} \\
\texttt{Ordinates14} & $|\gamma| \ge 14$ & \cite[Section 15.2, p.~389]{Titchmarsh1986} \\
\texttt{BPTN} & \eqref{eq:BPTN} and \eqref{eq:BPTN-R}, for $T \ge 10^{13}$ & \cite[Lemma 1, p.~743]{BPT2022} \\
\texttt{HSWN70}, \texttt{HSWHead14} & \eqref{eq:HSW}, for $T \ge 70$ and for $T \ge 14$ & \cite[Corollary 1.2, p.~221]{HSW2021}; \cite[Theorem 1.1]{BellottiWong} \\
\texttt{EvenGoldbachUpTo} & Lemma \ref{lem:GoldbachVerification} & \cite[p.~2033]{OSHP2014} \\
\bottomrule
\end{tabular}
\end{table}

Two of these hypotheses replace Lemma \ref{lem:SchoenfeldTheta}. In Lean the bound \eqref{eq:SchoenfeldTheta}, with a weak inequality, is not assumed; it is proved under the Riemann Hypothesis for $u \ge 10^{11}$, as \texttt{theta\_\allowbreak schoenfeld\_\allowbreak large}, from the zero count
\begin{equation}\label{eq:HSW}
\left|N(T) - \frac{T}{2\pi}\log\frac{T}{2\pi e} - \frac{7}{8}\right| \le 0.1038\log T + 0.2573\log\log T + 10.2425 .
\end{equation}
This is Corollary 1.2 of Hasanalizade, Shen and Wong \cite{HSW2021} as printed, with the constant $9.3675$ increased by $7/8$. Bellotti and Wong \cite[p.~2]{BellottiWong} report that $9.3675$ is a misprint for $9.4925$. Their own Theorem 1.1, which has $0.10076$, $0.24460$ and $8.08344$ in place of $0.1038$, $0.2573$ and $9.3675$ for $T \ge e$, implies \eqref{eq:HSW} term by term after $7/8$ is added to its constant, since $8.08344 + 7/8 < 10.2425$, so \eqref{eq:HSW} stands.

Under the hypotheses they need, the following are proved in Lean: Lemma \ref{lem:smooth-mean-square}, inside \texttt{A\_\allowbreak sq\_\allowbreak le\_\allowbreak u6806}; Lemma \ref{lem:counts}, in \texttt{Lemma26BPT.\allowbreak lean}; Lemma \ref{lem:diag}, as \texttt{diag\_\allowbreak u6806}; Theorem \ref{thm:J}, which is Proposition \ref{prop:Jpsi}, as \texttt{theorem2\_\allowbreak u6806}; and Lemma \ref{lem:transfer} and Section \ref{sec:bilinear}, inside \texttt{goldbach\_\allowbreak 445\_\allowbreak of\_\allowbreak J\_\allowbreak hsw}. Lemma \ref{lem:HadamardK} is proved only in this paper. Lemmas \ref{lem:ExplicitA}, \ref{lem:Ordinates14}, \ref{lem:BPTN} and \ref{lem:GoldbachVerification} are cited. The $2161$, $1226$ and $64$ pieces in the proof of Lemma \ref{lem:diag} are checked one by one with exact rational numbers, on the same endpoints; on some pieces the Lean files use a value of $q$ larger by less than $10^{-5}$, and the bounds \eqref{eq:case1} and \eqref{eq:case2} hold for both choices. The decimals of $M$ and $U$ and the values of $H_{\min}$ in Table \ref{tab:constants} and after it are computed in exact arithmetic and rounded; Lean checks $U < 0.24922$ and \eqref{eq:H-criterion} at $H = 4.44$. The axioms used are \texttt{propext}, \texttt{Classical.\allowbreak choice} and \texttt{Quot.\allowbreak sound}.

\subsection*{Data availability}
{\sloppy The Lean source of every theorem named here, with its imports and the build log, is public at \url{https://github.com/sthubbar/lean-lab-preprints}, commit \texttt{74c2d1ab2c27\allowbreak 16ff50d5ace2\allowbreak 19ce45eab05adb51}. The build command is \texttt{lake build Papers.GoldbachRH445}; it needs several GB of memory per certificate file and took more than an hour. The main theorem is registered in the Palomar registry as PALOMAR-2026-10-28-000002, \url{https://palomar-registry.org/entry.html?id=PALOMAR-2026-10-28-000002}.\par}

\medskip
\noindent
Steve Hubbard designed the research program and directed this work. AI tools, Claude and Gemini, were used to write the Lean code and draft the text. The author takes full responsibility for the content.

\end{document}